\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfauthor={Peter Graham},pdftitle={Elliptic curves with large Tate--Shafarevich 2-torsion over quadratic fields of least discriminant}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\Z}{\mathbf Z}
\DeclareMathOperator{\Sha}{Sha}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\radic}{rad}
\newcommand{\eps}{\varepsilon}
\title{Elliptic curves with large Tate--Shafarevich 2-torsion over quadratic fields of least discriminant}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{November 30, 2026\\[2pt] \small Zenodo archive: \url{https://doi.org/10.5281/zenodo.24699722}\\
\small \href{https://github.com/6/clank-lab/tree/least-quadratic-sha-v1/results/least-quadratic-sha/lean}{Lean development}}
\begin{document}
\maketitle
\begin{abstract}
Beneish, Kundu and Ray asked in 2021 for the least conductor of a quadratic field over which a fixed elliptic curve acquires many independent classes of order two. For every elliptic curve $E$ over the rationals, let $K$ range over the quadratic fields for which $\mathrm{Sha}(E/K)[2]$ has dimension at least $n$. We prove that the logarithm of the least absolute discriminant is asymptotic to $\tfrac12 n\log n$. The same law holds over real quadratic fields and for a subspace of $\mathrm{Sha}(E/K)[2]$ of dimension at least $n$ fixed pointwise by Galois and nondegenerate for the Cassels--Tate pairing. Qualitative unboundedness was proved by Matsuno and also by Clark and Sharif. Mazur and Rubin's twisting method underlies Ouyang and Xie's qualitative construction. Our unconditional lower bound, using Kramer's norm indices and Morgan and Paterson's Selmer comparison, rules out the rate $\log |\Delta_K|\sim n\log\log n$ asserted in Beneish, Kundu and Ray's Theorems 5.6 and 5.7. For the upper bound we take $K=\mathbb Q(\sqrt{Mb})$, where $M$ is the product of about $n/2$ suitable split primes. Graham and Ringrose's character estimate in Goldmakher's form supplies a positive $b\le M^\varepsilon$ realizing the required Legendre signs.

This work has not yet been reviewed by experts. The proofs, Lean formalization, code, text and mathematical reviews were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}
\medskip
\noindent\textit{2020 Mathematics Subject Classification.} 11G05, 11G40, 11L40.
\quad\textit{Keywords.} Quadratic fields, Selmer groups, Cassels--Tate pairing.

\section{Introduction}
Fix an elliptic curve $E/\Q$. For squarefree $d$, write $K=\Q(\sqrt d)$ and let $E^d$ be the quadratic twist of $E$ by the character of $K$. The two Galois eigenspaces of $E(K)\otimes\Q$ identify with $E(\Q)\otimes\Q$ and $E^d(\Q)\otimes\Q$, respectively. Write $V_K=\Sha(E/K)[2]$ for the classes killed by two in its Tate--Shafarevich group over a quadratic field $K$. These are classes of torsors soluble everywhere locally. All dimensions below are over $\F_2$. Write $\Delta_K$ for the discriminant of $K$. Let $D_E(n)$ be the minimum of $|\Delta_K|$ subject to $\dim V_K\ge n$.
Let $G=\operatorname{Gal}(K/\Q)=\langle\sigma\rangle$. Write $h(E,K)$ for the largest dimension of a subspace of $V_K$ fixed elementwise by $\sigma$ on which the Cassels--Tate pairing is nondegenerate. Put
\[
 D_E^{\rm CT}(n)=\min\{|\Delta_K|:h(E,K)\ge n\}.
\]

\begin{theorem}\label{thm:main}
For every fixed $E/\Q$,
\[
 \log D_E(n)\sim \tfrac12 n\log n,\qquad
 \log D_E^{\rm CT}(n)\sim \tfrac12 n\log n \qquad(n\to\infty).
\]
Both formulas hold with the minimum restricted to real quadratic fields. For every quadratic $K$, every pointwise $G$-fixed nondegenerate subspace $H\subseteq V_K$ of dimension $h(E,K)$ gives an orthogonal decomposition $\Sha(E/K)=H\oplus H^\perp$ for the Cassels--Tate pairing, with $G$-stable complement.
\end{theorem}

The number of cyclic factors of order exactly two in the quotient of $\Sha(E/K)[2^\infty]$ by its maximal divisible subgroup lies between $h(E,K)$ and $h(E,K)+2\dim\Sha(E/\Q)[2]$ (Section~\ref{sec:ct}).

Question~5.5 of Beneish, Kundu and Ray \cite{BKR}, posed in their 2021 preprint and published online in 2023, asks for the minimal conductor $f_K=|\Delta_K|$ for given $E/\Q$ and $n$. For $p=2$, with $\dim V_K\ge n$ as in their Theorems~5.6 and~5.7, Theorem~\ref{thm:main} determines the first-order asymptotic of its logarithm. Under Goldfeld's conjecture \cite[\S5.1.2]{BKR} and their no-exceptional-primes hypothesis, respectively, those theorems assert existence with
\[
 f_K\sim(\log n)^{n+c}/\exp(\operatorname{li}(n)),\qquad
 \operatorname{rank}_2\Sha(E/K)[2]\ge n .
\]
Here $c$ depends only on $E$, and $\operatorname{li}$ is the logarithmic integral. The asserted rate gives $\log f_K\sim n\log\log n$, which contradicts our unconditional lower bound $\log f_K\ge(\tfrac12-o(1))n\log n$ for large $n$. In the prime-product estimate leading to \cite[(5-2)]{BKR}, the $i$th good prime splitting completely in $\Q(E[2])$ is assigned the scale $\log(\omega(N)+i-1)$, where $N$ is the conductor of $E$. Chebotarev gives it order $i\log i$. The logarithm of the product of the first $k$ such primes is therefore asymptotic to $k\log k$.

Clark and Sharif \cite[Theorem 3]{CS} and Matsuno \cite[Proposition B]{Matsuno} proved unboundedness for fixed $E$ by different methods. Mazur and Rubin developed the method of varying ramified local conditions while controlling the twist Selmer group \cite[Corollary 3.4 and Proposition 4.2]{MR10}, \cite[Lemma 9.16 and Proposition 9.17]{MR18}. Ouyang and Xie \cite[Theorems 1.3, 1.4 and proof of Theorem 4.10]{OX} use it to allow arbitrarily many ramified primes. As Shiga observes \cite[introduction, p.~2]{Shiga}, in the quadratic case this gives unbounded $\dim V_K$ with bounded $\dim\Sel_2(E^d/\Q)$ for $K=\Q(\sqrt d)$. Qualitative unboundedness of $h(E,K)$ already follows by combining this construction with Shiga's Theorem~4.4 and the trace argument in Section~\ref{sec:ct}. What we add is the sharp discriminant cost, for both minima. Matsuno ramifies primes splitting completely in $\Q(E[2])$ and uses nonvanishing to control the twist rank. Beneish, Kundu and Ray pursue effective versions of this construction \cite[\S\S5.1.1--5.1.3]{BKR}. For the nonvanishing inputs see Ono and Skinner \cite[Corollary 3]{OS} and Ono \cite[Theorem 1]{Ono}. Here we bound the twist Selmer group directly.

In the complementary problem of varying the twist over a fixed $K$, Yu proves unboundedness of $\dim\Sha(E^d/K)[2]$ when $E(\Q)[2]=0$ and $K\ne\Q(\sqrt{\Delta_E})$, where $\Delta_E$ is a Weierstrass discriminant \cite[Theorem 1.1 and Corollary 1.2]{Yu}. For full rational two-torsion and no rational cyclic $4$-isogeny, Morgan and Paterson give a normal limiting distribution after centering and scaling this dimension \cite[Theorem 1.1 and Corollary 6.7]{MP}.

\paragraph{Proof overview.}
Outside a fixed set of places, each ramified prime contributes at most two dimensions. Thus $n$ classes require at least $n/2-O_E(1)$ distinct primes. Their product is bounded below by a factorial, giving the lower bound in Section~\ref{sec:necessary}. For the upper bound we use the first $k$ primes splitting completely in a fixed field, with product $M$. Each contributes two to the sum of local norm indices. Section~\ref{sec:local} chooses a ramified squareclass at each prime so that imposing these conditions leaves the original Selmer group unchanged.

To realize the choices simultaneously we need a positive multiplier $b\le M^\eps$ for each fixed $\eps>0$. The Burgess bound \cite{Burgess} does not give cancellation on intervals this short for arbitrarily small $\eps$. The prime factors of $M$ are small enough for the Graham--Ringrose estimate to do so. The contributions from primes dividing $b$ cancel in the lower bound for $\dim V_K$ (Section~\ref{sec:small}). Passing to the fixed nondegenerate summand costs at most $O(\eps k)+O_E(1)$ dimensions for large $k$ (Section~\ref{sec:ct}). Section~\ref{sec:lean} identifies the three finite steps checked in Lean: the local plane choice, the count of sign patterns and the rank loss on restriction.

\section{The lower bound}\label{sec:necessary}
Set $S_0=\Sel_2(E/\Q)$, $s=\dim S_0$ and $K=\Q(\sqrt d)$. At each place $v$ and $w\mid v$ let $N_{K_w/\Q_v}$ be the norm, the sum of the local Galois conjugates. Let $g$ be the sum of the dimensions of $E(\Q_v)/N_{K_w/\Q_v}E(K_w)$, zero at split places. Via $E^d[2]\simeq E[2]$, the local Kummer images for $E$ and $E^d$ lie in $H^1(\Q_v,E[2])$. Write $\mathcal C_v$ for their intersection and $\mathcal F_v$ for their sum. The global groups $\Sel_{\mathcal C}$ and $\Sel_{\mathcal F}$ consist of classes satisfying the respective conditions at every place. Thus $\Sel_{\mathcal C}=S_0\cap\Sel_2(E^d/\Q)$ has dimension $c\le s$. Morgan and Paterson give $\dim\Sel_{\mathcal F}=g+c$ \cite[Lemmas 4.3(iii) and 4.5]{MP}. Their Lemma~4.6, equation~(4.7) on p.~1122 of the journal version \cite{MP}, gives the Selmer version of Kramer's restriction--corestriction sequence \cite[Lemma 3]{Kramer}:
\[
 0\longrightarrow H^1(G,E(K)[2])
 \longrightarrow\Sel_{\mathcal F}\longrightarrow\Sel_2(E/K)
 \longrightarrow\Sel_{\mathcal C}.
\]
The left group has dimension at most two since a cocycle is determined by its value on a generator. The rightmost image has dimension at most $c$. Thus
\begin{equation}\label{eq:norm}
 g-2\le\dim\Sel_2(E/K)\le g+2s .
\end{equation}
The lower bound is also \cite[Lemma 4.10]{MP}.

At an odd good ramified prime $p$ the norm index is $w_p=\dim E(\F_p)[2]=\dim E[2]^{\operatorname{Frob}_p}$ \cite[Proposition 3]{Kramer}. At good unramified places the norm is surjective. At the remaining places (infinity, 2 and the bad primes) the local norm quotient is a quotient of $E(\Q_v)/2E(\Q_v)$ and has dimension at most three. Thus $g\le2\omega(|\Delta_K|)+O_E(1)$, where $\omega$ counts distinct prime divisors. The descent sequence
\[
 0\longrightarrow E(K)/2E(K)\longrightarrow\Sel_2(E/K)\longrightarrow V_K\longrightarrow0
\]
and \eqref{eq:norm} give $\dim V_K\le2\omega(|\Delta_K|)+O_E(1)$. If $r=\omega(|\Delta_K|)$, then $(r+1)!\le|\Delta_K|$, since the $i$th distinct prime is at least $i+1$. Hence $\dim V_K\ge n$ forces $r\ge n/2-O_E(1)$. Stirling gives $\log|\Delta_K|\ge\log((r+1)!)\ge(\tfrac12-o(1))n\log n$. Since $h(E,K)\le\dim V_K$ and restriction to real fields can only raise a minimum, this proves the lower bounds for both minima over all quadratic fields and over real quadratic fields.

\section{Upper bound via local conditions at split primes}\label{sec:local}
We use Mazur and Rubin's successive changes of local condition \cite{MR10,MR18} in the quadratic-space formulation of Klagsbrun, Mazur and Rubin \cite{KMR}. Ouyang and Xie use the same method to keep the twist Selmer dimension bounded as the ramified set grows \cite[Lemma 4.9 and proof of Theorem 4.10]{OX}. For a sharp cost we use the first available split primes. Let $\Sigma$ consist of the real place, 2 and the bad primes, and let $B$ be the product of its finite primes. Let $F$ be the compositum of $\Q(E[2])$ and the fixed fields of the kernels of the homomorphisms $\gamma\mapsto(c(\gamma),\rho(\gamma))$ into $E[2]\rtimes\operatorname{Aut}(E[2])$. Here $\rho$ is the action on $E[2]$, and $c$ runs through cocycles representing a basis of $S_0$. At the first $k$ primes $q_i\notin\Sigma$ splitting completely in $F$, the local action on $E[2]$ is trivial and $\operatorname{loc}_{q_i}S_0=0$. Set $M=\prod_{i=1}^k q_i$. The Chebotarev prime number theorem for this fixed field gives $q_k\sim [F:\Q] k\log k$, hence
\begin{equation}\label{eq:M}
 \log M\sim k\log k,\qquad P^+(M)=q_k=O_E(\log M),
\end{equation}
where $P^+$ denotes the largest prime factor.

At each $q_i$ the local cohomology is a split quadratic four-space. Its unramified Kummer plane $U$ and the local Kummer images $L_0,L_1$ of the two ramified twists are totally singular for a common quadratic refinement, a quadratic form whose polarization is the local Tate pairing. Both ramified planes are complementary to $U$ and to one another. These are the twisting data and common quadratic forms of Klagsbrun, Mazur and Rubin \cite[Definition 3.3(iii), Lemmas 3.7, 5.2 and 5.4, Proposition 5.8 and its proof]{KMR}. For the isotropy of the Kummer images see Poonen and Rains \cite[Proposition 4.10]{PR2}; their self-cup calculation for $E[2]$ is \cite[Proposition 3.11]{PR}.

\begin{lemma}\label{lem:local}
One can choose one ramified plane at each $q_i$ so that the Selmer group defined by these conditions and the Kummer images for $E$ everywhere else equals $S_0$.
\end{lemma}
\begin{proof}
Change the conditions at $q_i$ in order. Suppose the resulting global group before changing $q_i$ is still $S_0$ as a subspace. Replace the condition there by all of $H^1(\Q_{q_i},E[2])$ and let $Z$ be the localization of the resulting global group at $q_i$. It is totally singular by global reciprocity for the common quadratic forms, since the terms at all other places vanish. Moreover $Z\cap U=\operatorname{loc}_{q_i}S_0=0$. Write the space as $T\oplus T^\vee$, with $T=L_0$, $U=T^\vee$ and quadratic form $(x,f)\mapsto f(x)$. The projection of $Z$ to $T$ is injective. Thus $Z$ is the graph over a subspace of $T$ of a map $x\mapsto f_x\in T^\vee$ with $f_x(x)=0$ and $f_x(y)=f_y(x)$. In dimension two such a map extends to an alternating form on $T$. For a line spanned by $x$, the two alternating forms on $T$ give the two possible values of $f_x$ annihilating $x$. For domain zero or all of $T$ the extension is immediate. The two graphs are $L_0,L_1$, so $Z\subseteq L_j$ for some $j$ and $Z\cap L_{1-j}=0$. Both $U$ and $L_{1-j}$ therefore cut out the kernel of localization at $q_i$ in the relaxed Selmer group. Imposing $L_{1-j}$ leaves $S_0$ unchanged. Induction chooses all $k$ planes.
\end{proof}

\section{Upper bound via a small real twist}\label{sec:small}
\begin{lemma}\label{lem:signs}
Fix $\eps>0$. For all sufficiently large $k$, every vector of Legendre signs at $q_1,\ldots,q_k$ is realized by an integer $1\le b\le M^\eps$ coprime to $BM$.
\end{lemma}
\begin{proof}
Write $X=M^\eps$. Each nonempty subset of the $q_i$ gives a primitive character $\chi_Q$ modulo their squarefree product $Q$. Extend it by zero on nonunits. Graham and Ringrose's estimate \cite[Lemma 5.4]{GR}, in the form of Goldmakher's Theorem~3.1 \cite{Gold}, applies with $k=\ell$ and $K=2^\ell$ in Goldmakher's notation, for each fixed integer $\ell\ge1$. In his Lemma~4 take $r=2$: $Q$ is odd and squarefree, so the factor $q'=q'_r=\prod_{p<r}p^{v_p(Q)}$ equals one. Put $a_\ell=2^{\ell+3}-2$. For $1\le Y\le Q$, with $\tau$ the divisor count, it gives
\begin{equation}\label{eq:smooth}
 \left|\sum_{m\le Y}\chi_Q(m)\right|
 \ll_\ell Y^{1-(\ell+3)/a_\ell} Q^{1/a_\ell}
 \bigl(P^+(Q)\tau(Q)\log(2Q)\bigr)^{O_\ell(1)} .
\end{equation}
The last factor is $M^{o_\ell(1)}$ uniformly over $1<Q\mid M$, by \eqref{eq:M} and $\tau(Q)\le2^k$. Set $\eta=\eps/3$ and fix $\ell$ with $(\ell+3)(\eps-\eta)>2$. For $M^{\eps-\eta}/2\le Y<Q$, \eqref{eq:smooth} saves a fixed power of $M$ relative to $Y$, since $Q\le M$. For $Q\le Y$, complete periods contribute zero. Applying \eqref{eq:smooth} to the remaining length, at most $Q$, bounds the sum by $Q^{1-(\ell+2)/a_\ell}M^{o_\ell(1)}\le Y^{1-(\ell+2)/a_\ell}M^{o_\ell(1)}$. Thus throughout $Y\ge M^{\eps-\eta}/2$ the bound is $O_{E,\eps}(YM^{-\delta})$ for some $\delta=\delta(\eps)>0$.

On the integers $b\le X$ coprime to $BM$, expand the product of the $k$ sign indicators $(1+v_i(\frac b{q_i}))/2$ for the prescribed signs $v_i$. Before division by $2^k$ the principal contribution is
\[
 X\frac{\varphi(BM)}{BM}+O(\tau(BM))\gg X M^{-o(1)},
\]
since $\varphi(BM)/(BM)\ge2^{-\omega(BM)}$ and $\tau(BM)=M^{o(1)}$. Each nonprincipal contribution, up to a sign, is
\[
 \sum_{a\mid BM}\mu(a)\chi_Q(a)\sum_{m\le X/a}\chi_Q(m).
\]
Terms with $(a,Q)>1$ vanish. For $a\le M^\eta$ use the character bound with $Y=\lfloor X/a\rfloor$. The remaining terms have total absolute value at most $X\tau(BM)M^{-\eta}$. All $2^k-1=M^{o(1)}$ nonprincipal terms together cost $O_{E,\eps}(XM^{-\min(\eta,\delta)+o(1)})$. The number of matches is positive.
\end{proof}

At $q_i$, the parameter $d=Mb$ has valuation one. Its squareclass in $\Q_{q_i}^\times$ is determined by the residue of $d/q_i$ modulo squares in $\F_{q_i}^{\times}$. Since $M/q_i$ is fixed, prescribing $(\frac b{q_i})$ selects the required plane. Replace $b$ by its squarefree part $b_0$, preserving all signs. Put $d=Mb_0$ and $K=\Q(\sqrt d)$. Then $K$ is real and
\begin{equation}\label{eq:D}
 |\Delta_K|\le4Mb_0\le4M^{1+\eps}.
\end{equation}
The twist $E^d$ has the chosen conditions at the $q_i$ and the unramified conditions at good odd primes outside $d$ \cite[Proposition 5.9]{KMR}. Call the primes $p\mid b_0$ auxiliary primes. They are odd, good for $E$ and ramified in $K$. At $\Sigma$ and the auxiliary primes, replace the Kummer images of $E$ in Lemma~\ref{lem:local} by full local cohomology. The resulting group contains $\Sel_2(E^d/\Q)$. Localize this relaxed group at $\Sigma\cup\{p:p\mid b_0\}$ and reduce each component modulo the Kummer image of $E$. The kernel restores precisely the local conditions of Lemma~\ref{lem:local}, so it equals $S_0$. Each auxiliary quotient has dimension $w_p$ \cite[Lemma 3.7]{KMR}, and the fixed places cost $O_E(1)$. Thus
\begin{equation}\label{eq:twist}
 \dim\Sel_2(E^d/\Q)\le O_E(1)+\sum_{p\mid b_0} w_p
 \le O_E(1)+2\omega(b_0).
\end{equation}
Meanwhile $g\ge 2k+\sum_{p\mid b_0}w_p$. The two rational eigenspaces give $\rk E(K)=\rk E(\Q)+\rk E^d(\Q)$, and $\dim E(K)[2]\le2$. The Kummer sequence gives
\begin{align*}
 \dim V_K &\ge (g-2)-\rk E(\Q)-\dim\Sel_2(E^d/\Q)-2\\
 &\ge 2k+\sum_{p\mid b_0}w_p-\sum_{p\mid b_0}w_p-O_E(1)
\end{align*}
by \eqref{eq:norm} and \eqref{eq:twist}. Thus the auxiliary contributions cancel:
\begin{equation}\label{eq:raw}
 \dim V_K \ge 2k-O_E(1).
\end{equation}

\section{The Cassels--Tate pairing}\label{sec:ct}
Put $A=\Sha(E/K)[2^\infty]$, so $V_K=A[2]$. Write $\radic(V_K)$ for the subspace pairing to zero with all of $V_K$ under the restriction of the Cassels--Tate pairing, with values in $\tfrac12\Z/\Z\simeq\F_2$. Since $A[2]$ is finite, the compact Pontryagin dual of $A$ is a pro-$2$ $\Z_2$-module with finite quotient modulo two. Topological Nakayama and the structure theorem give $A=D\oplus T$ with $D$ divisible and $T$ finite. The elliptic Cassels--Tate pairing is alternating (the origin induces the principal polarization \cite[Theorem 5]{PS}) and invariant under field automorphisms. Cassels--Tate duality identifies its kernel with the maximal divisible subgroup \cite[I, Theorem 6.26]{Milne}. Distinct primary parts are orthogonal, so the induced form on $T$ is perfect. In $T$, bilinearity and equality of orders give $T[2]^\perp=2T$. Thus $T[2]\cap 2T=2T[4]$, and $D[2]=2D[4]$ gives
\[
 \radic(V_K)=2A[4].
\]
This classical identity is recorded in Shiga's Theorem~4.4(1) \cite{Shiga}. The rank of the Cassels--Tate pairing restricted to $V_K$, namely $\dim(V_K/\radic(V_K))$, counts the cyclic factors of order exactly two in $T$, since factors of higher order contribute entirely to the radical. This count is even because the form modulo its radical is alternating and nondegenerate.

Let $J=\Sha(E/\Q)[2^\infty]\oplus\Sha(E^d/\Q)[2^\infty]$. Using a twisting isomorphism $i:E^d_K\to E_K$, define $f:J\to A$ by the sum of the restrictions (compose the second with $i$). Send $x\in A$ to $u(x)=(\operatorname{cor}x,\operatorname{cor}(i^{-1}x))\in J$. Both maps preserve local triviality. For the nontrivial automorphism $\sigma$, write $\sigma_E$ and $\sigma_{E^d}$ for its actions on the two curves and on their cohomology. Conjugation of the twisting isomorphism gives $\sigma(i)=\sigma_E i\sigma_{E^d}^{-1}=-i$. Restriction after corestriction on the first component yields $1+\sigma_E$ on $A$. On the second, transported to $A$, it yields $i(1+\sigma_{E^d})i^{-1}=1-\sigma_E$. Therefore $fu=[2]$ and $2A[4]\subseteq f(J[4])$. Doubling on $J[4]$ has kernel $J[2]$ and image in $J[2]$. Write $t=\omega(b_0)$ for the number of auxiliary primes. By \eqref{eq:twist},
\begin{equation}\label{eq:rad}
 \dim\radic(V_K)\le\log_2\#J[4]\le 2\dim J[2]\le 4t+O_E(1).
\end{equation}

On $V_K$, $\sigma-1=1+\sigma=\operatorname{res}\operatorname{cor}$. Thus $W=V_K^G$ has codimension at most $\dim\Sha(E/\Q)[2]$. Restricting the form to $W$ deletes at most that many rows and columns in an adapted basis, losing at most twice the codimension in rank. A complement $H$ to the radical in $W$ has dimension equal to the restricted rank and carries a nondegenerate alternating form. No nondegenerate subspace of $W$ has greater dimension. Hence $\dim H=h(E,K)$ and $H$ consists of $h(E,K)/2$ hyperbolic pairs fixed pointwise. For any pointwise fixed nondegenerate subspace $H'\subseteq V_K$, evaluation on $H'$ maps the full $\Sha(E/K)$ onto $(H')^\vee$, since it restricts to an isomorphism on $H'$. Its kernel is $(H')^\perp$, which is $G$-stable by invariance of the pairing. This gives the asserted orthogonal decomposition, in particular for each $H$ attaining $h(E,K)$. In particular,
\begin{equation}\label{eq:fixed}
 h(E,K)\ge\dim V_K-\dim\radic(V_K)-2\dim\Sha(E/\Q)[2].
\end{equation}
Thus the count of cyclic factors of order two in $T$ differs from $h(E,K)$ by at most $2\dim\Sha(E/\Q)[2]$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Equations \eqref{eq:raw}, \eqref{eq:rad} and \eqref{eq:fixed} give $h(E,K)\ge2k-4t-O_E(1)$. Fix $0<\eps<2/5$, so that $2-5\eps>0$. The inequality $(t+1)!\le b_0\le M^\eps$ and \eqref{eq:M} imply $t\le(\eps+o_{E,\eps}(1))k$ by Stirling for each fixed $\eps$. For large $k$, $4(\eps+o_{E,\eps}(1))\le5\eps$. Hence $h(E,K)\ge(2-5\eps)k-C_E$ for all large $k$. Take $k=\lceil(n+C_E)/(2-5\eps)\rceil$. By \eqref{eq:D} the limsup of $\log D_E^{\rm CT}(n)/(n\log n)$ even over real fields is at most $(1+\eps)/(2-5\eps)$. Let $\eps\downarrow0$. These fields qualify for each minimum, and Section~\ref{sec:necessary} gives the matching lower bound. The thresholds depend on $E$ and $\eps$. The argument supplies no numerical or uniform threshold.
\end{proof}

\section{Formal verification}\label{sec:lean}
The following statements are collected in \texttt{lean/Challenge.lean}.
\begin{itemize}
\item \texttt{Challenge.localChoice}. In coordinates over $\F_2$ $(x,y,f,g)$ the form is $xf+yg$. The unramified plane $U$ has $x=y=0$; the two ramified planes have $(f,g)=(0,0)$ and $(f,g)=(y,x)$. If $Z$ is closed under addition, totally singular and $Z\cap U=\{0\}$, then $Z\cap L_b=\{0\}$ for some $b\in\{0,1\}$. Lemma~\ref{lem:local} identifies the actual Kummer planes with this model. The file checks that switching from $U$ to the disjoint ramified plane preserves the preimage under a localization map with image $Z$, and iterates this equality over the $k$ sites.
\item \texttt{Challenge.patternCount}. If every nonempty product of $k$ signs has sum bounded in absolute value by $\delta_0$ on a finite set $S$, the count $N$ matching any prescribed pattern satisfies
\[
 |2^kN-\# S|\le(2^k-1)\delta_0 .
\]
In Lemma~\ref{lem:signs}, $S$ is the set of integers up to $M^\eps$ coprime to $BM$ and the signs are Legendre symbols. Finite M\"obius inversion is also checked. The bound for the resulting character sums comes from \eqref{eq:smooth}.
\item \texttt{Challenge.fixedSpaceLoss}. For a finite-dimensional binary space $V$, an alternating form $B$ and a subspace $W$,
$\rk B-\rk(B|_W)\le 2\dim(V/W)$. Apply this with $V=V_K$ and $W=V_K^G$ in \eqref{eq:fixed}. The companion splitting lemma concerns finite-dimensional spaces; evaluation on $H$ in Section~\ref{sec:ct} proves the splitting in the full Tate--Shafarevich group.
\end{itemize}
The build pins Lean 4.34.0 and Mathlib
\texttt{5ed2965256430c3649e86755f9576b54eca72435}. The arithmetic identifications, reciprocity, Chebotarev, the smooth-modulus bound, the Selmer comparison, the Cassels--Tate duality theorem and the limiting argument enter through the cited literature and the written proof.

\end{document}